\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\hypersetup{hidelinks,pdfauthor={Sihan Chen},
pdftitle={The dimension-free symmetric Gaussian isoperimetric profile}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,d}
\newcommand{\ga}{\gamma}
\newcommand{\per}{P}
\newcommand{\HH}{\mathcal H}
\newcommand{\I}{\mathcal I}

\DeclareMathOperator{\Beta}{Beta}
\DeclareMathOperator{\Ric}{Ric}

\title[The dimension-free symmetric Gaussian isoperimetric profile]
{The dimension-free symmetric Gaussian isoperimetric profile:
finite attainment and critical rank}
\author{Sihan Chen}
\date{16 November 2026}

\begin{document}

\begin{abstract}
We determine the infimum of Gaussian perimeter over centrally symmetric
sets when the ambient dimension is allowed to vary. The answer is the
lower envelope of the perimeters of centered balls and their complements.
At every mass other than one half the infimum is attained in finite
dimension, proving the finite-attainment conjecture stated by Heilman.
Every attaining ball rank is at most
$1/(2|a-1/2|^2)$. At mass one half the value is $1/\sqrt\pi$ and no
finite-dimensional centrally symmetric set attains it. Every optimal
ball rank satisfies $k|a-1/2|^2\to1/(9\pi)$ as $a\to1/2$.
The profile has expansion
$\pi^{-1/2}-(3\sqrt\pi/2)|a-1/2|^2+O(|a-1/2|^4)$, and it yields
the sharp even Gaussian Cheeger inequality. The geometric input is Viana's
classification of isoperimetric regions in real projective spaces.
The additional step is a stability estimate that controls the smaller
of the two spherical ranks away from half volume and identifies the
only regime in which both ranks can escape to infinity.
\end{abstract}
\maketitle

\section{The profile and the main results}

The symmetric Gaussian isoperimetric problem asks how central symmetry
changes the least perimeter at a prescribed Gaussian volume. In this
paper the volume is fixed but the ambient dimension may vary. We
determine the resulting lower envelope, prove that a finite-dimensional
ball or its complement attains it away from half volume, and describe
the diverging optimal ball rank as the volume approaches one half.

Let $\ga_d$ be standard Gaussian probability measure on $\R^d$, with
density
\[
\phi_d(x)=(2\pi)^{-d/2}e^{-|x|^2/2}.
\]
For a set of locally finite perimeter put
\[
\per_{\ga_d}(E)=\int_{\partial^*E}\phi_d(x)\dd\HH^{d-1}(x).
\]
The perimeter is allowed to be infinite and is defined to be infinite
for measurable sets which do not have locally finite perimeter.
Symmetry always means central
symmetry, $E=-E$ up to a null set; neither convexity nor invariance under
the separate coordinate reflections is assumed. Define
\begin{align}
I_d(a)&=\inf\{\per_{\ga_d}(E):E=-E,\ \ga_d(E)=a\},\label{eq:Id}\\
I_\infty(a)&=\inf_{d\ge1}I_d(a),\qquad 0<a<1.\label{eq:Iinfty}
\end{align}
Our perimeter uses the ambient probability density on the boundary.
The surface-area convention in \cite{Hei21,Hei22} is
$\sqrt{2\pi}\,\per_{\ga_d}$.

For $k\ge1$ let
\begin{equation}\label{eq:chi}
\rho_k(r)=\frac{2^{1-k/2}}{\Gamma(k/2)}r^{k-1}e^{-r^2/2},\qquad
F_k(r)=\int_0^r\rho_k(t)\dd t,\qquad r>0.
\end{equation}
Write $R_k(a)=F_k^{-1}(a)$ and
\begin{equation}\label{eq:jk}
j_k(a)=\rho_k(R_k(a)).
\end{equation}
Thus $j_k(a)$ is the Gaussian perimeter of the centered ball of mass
$a$ in $\R^k$. A product with a Gaussian Euclidean factor does not
change either its mass or its perimeter.
An \emph{attaining ball rank at mass $a$} is an integer $k$ for which
$j_k(\max\{a,1-a\})=I_\infty(a)$. This is the dimension of the ball
factor, not the ambient dimension of an arbitrary minimizing set.

\subsection*{Background and relation to previous work}
The symmetric question originates in Barthe's work \cite{Bar01}.
His theorem for unconditional sets concerns an anisotropic perimeter;
the present paper uses the usual Euclidean Gaussian perimeter.
For that perimeter, Barchiesi and Julin \cite{BJ20} proved that strips
minimize at volumes sufficiently close to one, with a threshold
independent of dimension. Heilman \cite{Hei21,Hei22} obtained partial
classification results through Gaussian variations. La Manna's
local stability threshold for balls \cite{LM19} will enter our
quantitative rank bound through an explicit second-variation calculation.

The question of determining \eqref{eq:Iinfty} is stated explicitly in
\cite[Section 1.3]{Hei22}, together with the conjecture that its value is
realized in a finite dimension at every mass different from $1/2$.
The half-mass lower bound $1/\sqrt\pi$ is proposed in the introductory
discussion of \cite{Hei21}. The results below address these
dimension-free questions. Recent work of Barchiesi, Cagnetti, and
Julin \cite{BCJ26} develops a double-arc rearrangement for unconditional
sets and discusses a route through high-dimensional spheres. Milman
\cite{Mil26} resolves the fixed-dimensional symmetric problem in the
plane. Our result concerns the infimum over all finite dimensions and
does not require a classification in each prescribed dimension.

\begin{theorem}[Exact profile and finite attainment]\label{thm:profile}
For $0<a<1$, put $m=\max\{a,1-a\}$. Then
\begin{equation}\label{eq:profile}
I_\infty(a)=\inf_{k\ge1}\min\{j_k(a),j_k(1-a)\}
           =\inf_{k\ge1}j_k(m).
\end{equation}
If $a\ne1/2$, these infima are minima. A centered ball of mass $a$
when $a>1/2$, and the complement of a centered ball of mass $1-a$
when $a<1/2$, realizes $I_\infty(a)$ in a finite dimension.
Every integer $k$ with $j_k(m)=I_\infty(a)$ satisfies
\begin{equation}\label{eq:rankbound}
k\le\frac{1}{2|a-1/2|^2}.
\end{equation}
Consequently,
\begin{equation}\label{eq:stabilization}
I_d(a)=I_\infty(a)
\quad\text{if}\quad
d\ge\left\lceil\frac{1}{2|a-1/2|^2}\right\rceil,
\end{equation}
and a round cylinder or its complement realizes this value.
At the exceptional mass,
\begin{equation}\label{eq:halfvalue}
I_\infty(1/2)=\frac1{\sqrt\pi}.
\end{equation}
This value is approached by centered half-mass balls as their dimension
tends to infinity, but it is not realized by any finite-dimensional
centrally symmetric set.
\end{theorem}

\begin{theorem}[Critical rank]\label{thm:critical}
Let $\delta>0$ tend to zero and choose any attaining ball rank
$k=k(\delta)$ in
$I_\infty(1/2+\delta)=j_k(1/2+\delta)$. Then
\begin{equation}\label{eq:criticaldimension}
k(\delta)\delta^2\longrightarrow\frac1{9\pi}.
\end{equation}
Moreover,
\begin{equation}\label{eq:criticalprofile}
I_\infty(1/2+\delta)
=\frac1{\sqrt\pi}-\frac{3\sqrt\pi}{2}\delta^2+O(\delta^4).
\end{equation}
By symmetry the same expansion holds on the other side of $1/2$.
In particular, $I_\infty$ is differentiable at $1/2$, with derivative
zero.
\end{theorem}

\begin{corollary}[Sharp even Gaussian Cheeger inequality]\label{cor:Cheeger}
Every centrally symmetric set of finite Gaussian perimeter satisfies
\begin{equation}\label{eq:Cheeger}
\per_{\ga_d}(E)\ge\frac2{\sqrt\pi}
\min\{\ga_d(E),1-\ga_d(E)\}.
\end{equation}
For every even Lipschitz function $f:\R^d\to\R$,
\begin{equation}\label{eq:L1}
\inf_{c\in\R}\int|f-c|\dd\ga_d
\le\frac{\sqrt\pi}{2}\int|\nabla f|\dd\ga_d.
\end{equation}
Both constants are optimal when all finite dimensions are considered.
The constant $c$ on the left of \eqref{eq:L1} can be any median of $f$.
\end{corollary}

\begin{remark}[Scope]\label{rem:scope}
Theorem~\ref{thm:profile} determines the profile with the dimension
unrestricted and proves finite attainment away from half mass. It does
not assert the formula
\[
I_d(a)=\min_{1\le k\le d}\min\{j_k(a),j_k(1-a)\}
\]
for every prescribed smaller dimension $d$, and it does not classify
every equality case.
Those fixed-dimension assertions are stronger. The results here also do
not assert that every intermediate integer occurs as an optimal rank.
In particular, \eqref{eq:criticaldimension} describes the ranks in the
ball representation of the dimension-free profile, not a classification
of all minimizers or a formula for their least possible ambient dimension.
\end{remark}

\subsection*{Geometric input and proof strategy}
Viana's theorem \cite[Corollary 1.3]{Via23} classifies antipodally
invariant isoperimetric regions on a sphere as thresholds of a squared
coordinate projection. Their masses are beta probabilities. We first
use their second variation to locate the threshold within one unit of
the first block dimension. A two-block central limit argument then
shows that both block dimensions can diverge only at mass one half.
Fixed ranks converge to Gaussian balls, while the escaping ranks have
perimeter tending to $1/\sqrt\pi$. We transfer this profile limit to
arbitrary Gaussian sets using the exact perimeter formula for a
spherical lift.

The related Poincar\'e-limit strategy and the role of the smaller
spherical rank are discussed in
\cite[Appendix B, Remark 8]{BCJ26}. The rank estimate proved below is
what makes that limiting argument compact away from half mass.
The self-shrinker classification from \cite[Theorem 6.1]{Hei22} is used
only in the last step excluding finite-dimensional attainment at half
mass; it is not needed to compute the profile.
More precisely, Sections~\ref{sec:sphere}--\ref{sec:transfer} determine
the profile and prove finite attainment. Section~\ref{sec:rank} proves
the quantitative bound. Section~\ref{sec:critical} obtains the critical
expansion without assuming nonattainment. Its differentiability
consequence then supplies the zero-multiplier hypothesis needed in
Section~\ref{sec:nonattainment}.

\section{Spherical profiles and stability}\label{sec:sphere}

Throughout the spherical argument $N\ge4$ is even. This subsequence is
sufficient for the Gaussian limit and permits an exactly balanced test
at half mass. Let $\sigma_N$ be normalized surface measure on
$S^{N-1}(\sqrt N)\subset\R^N$. Spherical perimeter is the boundary
area divided by the total area of this sphere, with the metric of
radius $\sqrt N$. Denote the antipodal isoperimetric profile by
\[
\I_N(a)=\inf\{\per_{\sigma_N}(A):A=-A,\ \sigma_N(A)=a\}.
\]

\begin{proposition}[Viana's classification in probability coordinates]
\label{prop:sphere}
For $1\le r\le N-1$, write $s=N-r$ and let $t=t_{N,r}(a)$ be the
$a$-quantile of $\Beta(r/2,s/2)$. Then
\begin{equation}\label{eq:sphericalprofile}
\I_N(a)=\min_{1\le r\le N-1}J_{N,r}(a),\qquad
J_{N,r}(a)=\frac2{\sqrt N}\sqrt{t(1-t)}\,
\frac{t^{r/2-1}(1-t)^{s/2-1}}{B(r/2,s/2)}.
\end{equation}
The corresponding region is, after rotation,
\begin{equation}\label{eq:tube}
A_{N,r,t}=\left\{x\in S^{N-1}(\sqrt N):
\frac{x_1^2+\cdots+x_r^2}{N}\le t\right\}.
\end{equation}
\end{proposition}

\begin{proof}
The quotient map to real projective space is a two-sheeted local
isometry. An antipodally invariant finite-perimeter set descends to
the quotient; its volume, boundary area, and the total ambient volume
are all divided by two. Thus the normalized isoperimetric problems
agree. Apply \cite[Corollary 1.3 and Section 4.1]{Via23}; the latter
section includes finite-perimeter regions and the possible singular
set. Rescaling the metric to radius $\sqrt N$ preserves the
classification and rescales normalized perimeter by $N^{-1/2}$.
Complements can be put in the
form \eqref{eq:tube} by interchanging the two coordinate blocks.
For a uniform point on the sphere the variable
$T=(x_1^2+\cdots+x_r^2)/N$ has the indicated beta distribution.
Its tangent gradient has length
$2\sqrt{T(1-T)}/\sqrt N$. Coarea gives
\eqref{eq:sphericalprofile}.
\end{proof}

\begin{lemma}[Uniform continuity of the spherical profiles]
\label{lem:concavity}
The functions $\I_N$ are concave and symmetric about $1/2$, and
\begin{equation}\label{eq:uniformbound}
0\le\I_N(a)\le\sqrt{2/\pi}.
\end{equation}
They have a common Lipschitz bound on every compact subinterval of
$(0,1)$.
\end{lemma}

\begin{proof}
Put $\theta=\arcsin\sqrt T$. Its density on $(0,\pi/2)$ is
\[
g(\theta)=\frac2{B(r/2,s/2)}
\sin^{r-1}\theta\cos^{s-1}\theta.
\]
The function $\log g$ is concave. If $G$ is its distribution function,
then $a\mapsto g(G^{-1}(a))$ is concave, since its second derivative is
$(\log g)''(G^{-1}(a))/g(G^{-1}(a))$. This function divided by
$\sqrt N$ is $J_{N,r}$. The infimum of concave functions is concave,
so \eqref{eq:sphericalprofile} proves concavity of $\I_N$.
Complementation gives its symmetry.

For $r=1$, the maximum of $g$ is $2/B(1/2,(N-1)/2)$. The
gamma-ratio estimate
\[
\frac{\Gamma(x+1/2)}{\Gamma(x)}\le\sqrt x,\qquad x>0,
\]
follows from Cauchy--Schwarz applied to a gamma random variable.
It yields
\[
\I_N(a)\le\frac{2\Gamma(N/2)}{
\sqrt{\pi N}\,\Gamma((N-1)/2)}<\sqrt{2/\pi}.
\]
The lower envelope tends to zero at both endpoints: use $r=N-1$ at
zero and $r=1$ at one. A nonnegative concave function bounded by a
fixed constant and vanishing at the endpoints has a uniformly bounded
slope on $[\varepsilon,1-\varepsilon]$. This proves the last assertion.
\end{proof}

\begin{lemma}[Stable thresholds]\label{lem:pinching}
Suppose \eqref{eq:tube} minimizes the antipodal perimeter problem and
$r,s\ge2$. Then
\begin{equation}\label{eq:pinching}
\frac{r-1}{N}\le t\le\frac{r+1}{N}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\Sigma=\partial A_{N,r,t}$. The boundary is
$S^{r-1}(\sqrt{Nt})\times S^{s-1}(\sqrt{N(1-t)})$.
Up to the common choice of orientation, its principal curvatures are
$\sqrt{(1-t)/(Nt)}$ with multiplicity $r-1$, and
$-\sqrt{t/(N(1-t))}$ with multiplicity $s-1$.
Since the ambient Ricci curvature in a unit direction is $(N-2)/N$,
the Jacobi potential is
\begin{equation}\label{eq:Q}
|A|^2+\Ric(\nu,\nu)
=\frac1N\left(\frac{r-1}{t}+\frac{s-1}{1-t}\right).
\end{equation}
For an even smooth normal speed $f$ with $\int_\Sigma f=0$, stability
gives
\[
Q_\Sigma(f)=\int_\Sigma
\bigl(|\nabla_\Sigma f|^2-(|A|^2+\Ric(\nu,\nu))f^2\bigr)
\dd\HH^{N-2}\ge0.
\]
Indeed, $\nu(-x)=-\nu(x)$, so an even normal speed produces an
antipodal normal graph. Adding a constant normal displacement of
order two enforces the volume constraint exactly: the derivative of
volume in the constant direction is the positive boundary area, so
the implicit function theorem applies. This correction does not
alter the constrained quadratic form above.

Take a nonzero degree-two spherical harmonic on the first factor
and make it constant on the second. It is even and has zero mean
on the product, and its Laplace eigenvalue is $2r/(Nt)$.
Substitution in $Q_\Sigma(f)\ge0$ gives
\[
\frac{r-1}{t}+\frac{s-1}{1-t}\le\frac{2r}{t},
\]
which is $Nt\le r+1$. A degree-two harmonic in the second block gives
$Nt\ge r-1$.
These harmonics exist precisely in the range needed here,
$r,s\ge2$. No pinching claim is made when a block has dimension one.
\end{proof}

\begin{lemma}[Escape of both ranks forces half mass]
\label{lem:escape}
Let $r_N+s_N=N$ and $r_N,s_N\to\infty$. If
$|Nt_N-r_N|\le1$, then
\begin{equation}\label{eq:escapemass}
\mathbb P\{\Beta(r_N/2,s_N/2)\le t_N\}\longrightarrow\frac12.
\end{equation}
Consequently, at each fixed mass $a\ne1/2$, the smaller rank of any
spherical isoperimetric minimizer stays bounded as $N\to\infty$.
\end{lemma}

\begin{proof}
Suppress the subscript $N$. Let $U$ and $V$ be independent chi-square
variables of degrees $r$ and $s$. Then $T=U/(U+V)$ has the beta law.
Set $D=\sqrt{2rsN}$ and
\[
W=\frac{s(U-r)-r(V-s)}D
=\sqrt{\frac sN}\frac{U-r}{\sqrt{2r}}
-\sqrt{\frac rN}\frac{V-s}{\sqrt{2s}}.
\]
The two standardized variables converge to independent standard
normals. Along any subsequence the two coefficients have a further
convergent subsequence, and their squared sum is one. Thus $W$
converges to a standard normal without a restriction on $r/N$.
Also
\[
\mathbb E\frac{U+V}D
=\sqrt{\frac1{2r}+\frac1{2s}}\longrightarrow0.
\]
For $c=\pm1$ there is the exact equivalence
\[
T\le\frac{r+c}{N}
\quad\Longleftrightarrow\quad W\le c\frac{U+V}D.
\]
The probabilities at both endpoints tend to $1/2$, by convergence in
distribution of $W$ and convergence in probability of the right-hand
threshold to zero. Squeezing proves \eqref{eq:escapemass}.

If the smaller minimizing rank were unbounded at a fixed nonhalf
mass, a subsequence would have both ranks tending to infinity.
Lemma~\ref{lem:pinching} would then contradict
\eqref{eq:escapemass}. A rank equal to one already has bounded
smaller rank and needs no stability estimate.
\end{proof}

\section{The two profile limits}

\begin{lemma}[Fixed-rank and escaping-rank limits]\label{lem:limits}
For every fixed $k\ge1$,
\begin{equation}\label{eq:fixedrank}
J_{N,k}(a)\longrightarrow j_k(a)
\end{equation}
locally uniformly for $a\in(0,1)$. If $r+s=N$, both $r$ and $s$
tend to infinity, and $|Nt-r|\le1$, then the perimeter of
\eqref{eq:tube} tends to $1/\sqrt\pi$.
\end{lemma}

\begin{proof}
For fixed $k$, the density of $X=NT$, with
$T\sim\Beta(k/2,(N-k)/2)$, is
\[
\frac{\Gamma(N/2)N^{-k/2}}
{\Gamma(k/2)\Gamma((N-k)/2)}
x^{k/2-1}(1-x/N)^{(N-k)/2-1},\qquad 0<x<N.
\]
Denote this density by $f_{N,k}$. The gamma-ratio asymptotic and
$(1-x/N)^{(N-k)/2-1}\to e^{-x/2}$ show that it converges locally
uniformly on $(0,\infty)$ to the chi-square density $f_k$.
For convergence in distribution, write
$X=U/((U+V)/N)$ with independent $U\sim\chi_k^2$ and
$V\sim\chi_{N-k}^2$. The denominator tends to one in probability,
so $X\Rightarrow\chi_k^2$. The limiting distribution function is
continuous and strictly increasing; hence its interior quantiles
converge, uniformly on each compact mass interval. In particular,
if $x_{N,k}(a)=Nt_{N,k}(a)$, then
\[
x_{N,k}(a)\longrightarrow R_k(a)^2,\qquad
J_{N,k}(a)=2\sqrt{x_{N,k}(a)}
\sqrt{1-x_{N,k}(a)/N}\,f_{N,k}(x_{N,k}(a)).
\]
The quantiles stay in a compact subset of $(0,\infty)$ on such a
mass interval. Passing to the limit in this formula, and using
$2r f_k(r^2)=\rho_k(r)$, proves \eqref{eq:fixedrank} with the
asserted uniformity.

For the second assertion put $p=r/N$. At $t=p$ the perimeter equals
\begin{equation}\label{eq:Jatp}
\frac2{\sqrt N}
\frac{p^{(r-1)/2}(1-p)^{(s-1)/2}}{B(r/2,s/2)}.
\end{equation}
Stirling's formula gives, uniformly whenever both $r$ and $s$ tend
to infinity,
\[
B(r/2,s/2)=2\sqrt\pi\,
\frac{r^{(r-1)/2}s^{(s-1)/2}}{N^{(N-1)/2}}
\exp\bigl(O(1/r+1/s)\bigr).
\]
All powers therefore cancel in \eqref{eq:Jatp}, leaving
$\pi^{-1/2}\exp(O(1/r+1/s))$.
For completeness, the derivative of the logarithm of the numerator,
at $p$, is
\[
\frac N2\left(\frac1s-\frac1r\right),
\]
and its second derivative between $p$ and a point at distance at most
$1/N$ is $O(N^2(1/r+1/s))$. Moving $t$ within the pinching interval
therefore changes the logarithm by $O(1/r+1/s)$. These estimates
remain valid when $p\to0$ or $p\to1$, since the relative shift in
each block is at most the reciprocal of its rank.
\end{proof}

\begin{lemma}[A strict half-mass gap in every finite rank]
\label{lem:mediangap}
For every $k\ge1$,
\begin{equation}\label{eq:mediangap}
j_k(1/2)>\frac{e^{1/(18k)}}{\sqrt\pi}>\frac1{\sqrt\pi},
\qquad
\lim_{k\to\infty}j_k(1/2)=\frac1{\sqrt\pi}.
\end{equation}
Moreover, as $k\to\infty$,
\begin{equation}\label{eq:medianexpansion}
R_k(1/2)^2=k-\frac23+O(k^{-1}),\qquad
j_k(1/2)=\frac1{\sqrt\pi}
\left(1+\frac1{18k}+O(k^{-2})\right).
\end{equation}
\end{lemma}

\begin{proof}
Let $M(x)$ be the median of a gamma variable of shape $x$ and scale
one. The Chen--Rubin lower bound \cite{CR86} and
\cite[Proposition 3.6]{BP06} give
\[
x-\frac13<M(x)<x\exp\left(-\frac1{3x}\right),\qquad x>0.
\]
For the upper estimate, the cited proposition in the published
version of \cite{BP06} states that
$x\log(x/M(x))$ decreases to $1/3$, which yields the displayed strict
bound. Hence, writing $u_k=R_k(1/2)^2$,
\begin{equation}\label{eq:medianbounds}
k-\frac23<u_k<k e^{-2/(3k)}=:v_k.
\end{equation}
The chi density decreases above its mode, whose square is $k-1$;
this includes $k=1$, for which the mode is zero. Both quantities in
\eqref{eq:medianbounds} lie above that mode. The upper Stirling bound
\[
\Gamma(x)<\sqrt{2\pi}\,x^{x-1/2}e^{-x+1/(12x)}
\]
therefore gives
\begin{align*}
\log\bigl(\sqrt\pi\,j_k(1/2)\bigr)
&>\log\bigl(\sqrt\pi\,\rho_k(\sqrt{v_k})\bigr)\\
&>-\frac{k-1}{3k}
  +\frac k2(1-e^{-2/(3k)})-\frac1{6k}\\
&>\frac1{18k}.
\end{align*}
The last step uses $1-e^{-x}>x-x^2/2$ for $x>0$.
The two median bounds also imply the first expansion in
\eqref{eq:medianexpansion}. Put $b=u_k-k=-2/3+O(k^{-1})$.
The density formula and Stirling's expansion give explicitly
\begin{align*}
\log\bigl(\sqrt\pi\,j_k(1/2)\bigr)
&=-\frac1{6k}+\frac{k-1}{2}\log(1+b/k)-\frac b2+O(k^{-3})\\
&=\frac1{18k}+O(k^{-2}),
\end{align*}
which proves the remaining assertions.
\end{proof}

Define for now
\begin{equation}\label{eq:C}
C(a)=\inf_{k\ge1}\min\{j_k(a),j_k(1-a)\}.
\end{equation}
We set $C(0)=C(1)=0$. This gives continuity at the endpoints, since
$0\le C(a)\le j_1(1-a)$ near zero and
$0\le C(a)\le j_1(a)$ near one. Interior continuity will follow
from the proposition below.

\begin{proposition}[Limit of the spherical profiles]\label{prop:profilelimit}
As even $N\to\infty$,
\begin{equation}\label{eq:profilelimit}
\I_N(a)\longrightarrow C(a)
\end{equation}
locally uniformly on $(0,1)$. The function $C$ is concave and
symmetric. If $a\ne1/2$, the infimum in \eqref{eq:C} is attained by
some finite rank. At $a=1/2$, $C(a)=1/\sqrt\pi$.
\end{proposition}

\begin{proof}
Fix $a\ne1/2$ and choose a minimizing rank for each sphere.
Lemma~\ref{lem:escape} bounds its smaller rank. On a subsequence this
rank is a fixed integer $k$, and one of the two block orientations is
fixed. Lemma~\ref{lem:limits} then identifies the limiting perimeter
as $j_k(a)$ or $j_k(1-a)$, which is at least $C(a)$. Conversely,
testing any fixed rank in either orientation gives
\[
\limsup_{N\to\infty}\I_N(a)
\le\inf_{k\ge1}\min\{j_k(a),j_k(1-a)\}=C(a).
\]
Every subsequential limit is therefore $C(a)$, and a fixed rank on a
subsequence realizes this value.

At $a=1/2$, the test $r=s=N/2$ has quantile exactly $t=1/2$ and its
perimeter tends to $1/\sqrt\pi$ by Stirling's formula. A bounded
smaller minimizing rank on any subsequence would instead have a
limit $j_k(1/2)>1/\sqrt\pi$, by Lemma~\ref{lem:mediangap}. Thus both
minimizing ranks tend to infinity. Lemmas~\ref{lem:pinching} and
\ref{lem:limits} give the matching limit $1/\sqrt\pi$. This is also
$C(1/2)$ by Lemma~\ref{lem:mediangap}.

Finally Lemma~\ref{lem:concavity} supplies equicontinuity on each
compact mass interval. The pointwise limit is consequently continuous
and the convergence is locally uniform. Concavity and symmetry pass
to the limit.
\end{proof}

\section{Transfer to arbitrary Gaussian sets}\label{sec:transfer}

\begin{lemma}[Exact perimeter of a spherical lift]\label{lem:lift}
Let $E\subset\R^d$ be bounded with smooth boundary, and let
\[
\widehat E_N=\{x\in S^{N-1}(\sqrt N):(x_1,\ldots,x_d)\in E\}.
\]
For all sufficiently large $N$,
\begin{align}
\sigma_N(\widehat E_N)&=\int_E w_{N,d}(x)\dd x,\label{eq:liftmass}\\
\per_{\sigma_N}(\widehat E_N)
&=\int_{\partial E}w_{N,d}(x)
\sqrt{1-\frac{\langle x,\nu_E(x)\rangle^2}{N}}
\dd\HH^{d-1}(x),\label{eq:liftperimeter}
\end{align}
where
\begin{equation}\label{eq:projectiondensity}
w_{N,d}(x)=\frac{\Gamma(N/2)}
{\Gamma((N-d)/2)(\pi N)^{d/2}}
\left(1-\frac{|x|^2}{N}\right)^{(N-d-2)/2},
\qquad |x|<\sqrt N.
\end{equation}
In particular, the mass and perimeter in \eqref{eq:liftmass}--
\eqref{eq:liftperimeter} converge to $\ga_d(E)$ and
$\per_{\ga_d}(E)$.
\end{lemma}

\begin{proof}
The projection of normalized spherical measure onto the first $d$
coordinates has density \eqref{eq:projectiondensity}, which gives
\eqref{eq:liftmass}. Let $g$ be a signed distance function to
$\partial E$ near the boundary. On the sphere its pullback has tangent
gradient of squared length
\[
|\nabla g|^2-\frac{\langle x,\nabla g\rangle^2}{N}
=1-\frac{\langle x,\nu_E\rangle^2}{N}.
\]
For clarity, let $\eta_\varepsilon$ be an approximate identity on
the real line, supported near zero, and let $\pi_d$ be projection
onto the first $d$ coordinates. Coarea on the sphere expresses
the perimeter of the lift as the limit of
\[
\int_{S^{N-1}(\sqrt N)}
\eta_\varepsilon(g(\pi_d y))
\bigl|\nabla_S(g\circ\pi_d)(y)\bigr|\dd\sigma_N(y).
\]
Disintegration replaces this integral by the integral over $\R^d$
against $w_{N,d}(x)\dd x$, with the same square-root gradient
factor. Euclidean coarea for the signed distance $g$ then gives
\eqref{eq:liftperimeter} as $\varepsilon\downarrow0$.
Since $E$ is bounded and $N$ is
large, the projection is a submersion near this boundary and has no
additional boundary contribution there. On each fixed compact set,
$w_{N,d}\to\phi_d$ uniformly and the square-root factor tends
uniformly to one. The asserted limits follow.
\end{proof}

\begin{lemma}[Smooth approximation with central symmetry]
\label{lem:approximation}
If $E\subset\R^d$ is centrally symmetric and
$\per_{\ga_d}(E)<\infty$, there are bounded open centrally symmetric
sets $E_j$ with smooth boundary such that
\[
\ga_d(E_j\mathbin{\triangle}E)\longrightarrow0,
\qquad
\per_{\ga_d}(E_j)\longrightarrow\per_{\ga_d}(E).
\]
The approximating volumes need not equal $\ga_d(E)$ exactly.
\end{lemma}

\begin{proof}
We give the weighted and symmetric details of the usual strict
finite-perimeter approximation; see \cite{Mag12} for the underlying
$BV$ approximation and coarea theorems. For almost every $R>0$,
\[
\per_{\ga_d}(E\cap B_R)
\le\per_{\ga_d}(E;B_R)+\per_{\ga_d}(B_R).
\]
The last term is a constant times $R^{d-1}e^{-R^2/2}$, hence tends
to zero. Together with weighted lower semicontinuity, this proves
strict convergence of the symmetric truncations as $R\to\infty$.
It remains to approximate a bounded symmetric set $A$.

Let $u_\varepsilon=\mathbf1_A*\zeta_\varepsilon$, where
$\zeta_\varepsilon$ is nonnegative, smooth, compactly supported,
even, and has integral one. Then $0\le u_\varepsilon\le1$,
$u_\varepsilon(-x)=u_\varepsilon(x)$, and its support is bounded.
Convolution and Fubini yield
\[
\int \phi_d|\nabla u_\varepsilon|\dd x
\le \int (\phi_d*\zeta_\varepsilon)\dd|D\mathbf1_A|
\longrightarrow \per_{\ga_d}(A).
\]
Here $A$ has finite ordinary perimeter because the weight is bounded
away from zero on its compact support. Weighted lower semicontinuity
gives the reverse limiting inequality, so the displayed weighted
variations converge.

Fix $0<\eta<1/2$. For every $t\in[\eta,1-\eta]$,
\[
\ga_d(\{u_\varepsilon>t\}\mathbin{\triangle}A)
\le\eta^{-1}\|u_\varepsilon-\mathbf1_A\|_{L^1(\ga_d)}.
\]
Weighted coarea and Sard's theorem allow a regular value
$t_\varepsilon\in[\eta,1-\eta]$ with
\[
\per_{\ga_d}(\{u_\varepsilon>t_\varepsilon\})
\le\frac{\int\phi_d|\nabla u_\varepsilon|\dd x}{1-2\eta}
+\varepsilon.
\]
These superlevel sets are smooth, bounded, and centrally symmetric.
Let $\eta$ decrease to zero, choose $\varepsilon$ so that the
$L^1$ error is $o(\eta)$, and use lower semicontinuity again.
This produces strict approximation of $A$. A final diagonal choice
over the truncations proves the lemma.
\end{proof}

\begin{proposition}[Gaussian lower bound and exact profile]
\label{prop:Gaussian}
For every centrally symmetric Gaussian finite-perimeter set,
\begin{equation}\label{eq:Gaussianlower}
\per_{\ga_d}(E)\ge C(\ga_d(E)).
\end{equation}
Consequently $I_\infty=C$.
\end{proposition}

\begin{proof}
The assertion at mass zero or one is immediate. For interior mass,
first suppose $E$ is bounded and smooth. Its lift is antipodally
invariant, so
\[
\per_{\sigma_N}(\widehat E_N)
\ge\I_N(\sigma_N(\widehat E_N)).
\]
Write $a_N=\sigma_N(\widehat E_N)$ and $a=\ga_d(E)$. By
Lemma~\ref{lem:lift}, $a_N\to a$, so these masses belong to a fixed
compact interval $K\subset(0,1)$ for all large $N$. In particular,
\[
|\I_N(a_N)-C(a)|
\le\sup_{b\in K}|\I_N(b)-C(b)|+|C(a_N)-C(a)|\longrightarrow0
\]
by Proposition~\ref{prop:profilelimit}. Taking the perimeter limit
now proves \eqref{eq:Gaussianlower} for smooth bounded sets.
For a general set of finite Gaussian perimeter, apply
Lemma~\ref{lem:approximation} and continuity of $C$. This also
explains why neither the spherical lift nor the smooth approximation
has to preserve the mass exactly. Infinite perimeter causes no
difficulty.

Thus $I_\infty(a)\ge C(a)$. Centered balls of mass $a$ in every rank,
and complements of centered balls of mass $1-a$, give the reverse
inequality in \eqref{eq:C}. At half mass their limiting value is
provided by Lemma~\ref{lem:mediangap}. Hence $I_\infty=C$ at all
interior masses.
\end{proof}

\section{Orientation and a quantitative rank bound}\label{sec:rank}

\begin{lemma}[The larger-mass ball is preferred]\label{lem:orientation}
For $k\ge1$ and $0<a<1/2$,
\begin{equation}\label{eq:orientation}
j_k(a)>j_k(1-a).
\end{equation}
\end{lemma}

\begin{proof}
For $k=1$, the density $\rho_1$ is strictly decreasing. Suppose
$k>1$ and put
\[
V(r)=\frac{r^2}{2}-(k-1)\log r.
\]
It is strictly convex, has its minimum at $r_0=\sqrt{k-1}$, and
$V''$ is strictly decreasing. For $v>V(r_0)$, let $r_-(v)<r_0<r_+(v)$
be the two inverse branches. Define
$p_-(v)=-V'(r_-(v))$ and $p_+(v)=V'(r_+(v))$. Both vanish at the
minimum level, and
\[
\frac{d}{dv}p_\pm(v)^2=2V''(r_\pm(v)).
\]
It follows that $p_-(v)>p_+(v)$ above the minimum. At points of equal
density, the left and right tail probabilities are proportional to
\[
\int_v^\infty\frac{e^{-w}}{p_-(w)}\dd w
\quad\text{and}\quad
\int_v^\infty\frac{e^{-w}}{p_+(w)}\dd w,
\]
respectively. The right tail is strictly larger.

If $R_k(a)\ge r_0$, both relevant quantiles lie on the decreasing
branch and \eqref{eq:orientation} is immediate. Otherwise let $y>r_0$
have the same density as $R_k(a)$. The right-tail comparison gives
$1-F_k(y)>a$, whence $y<R_k(1-a)$. The density is decreasing on this
branch, so again \eqref{eq:orientation} follows.
\end{proof}

\begin{lemma}[A uniform density bound]\label{lem:densitybound}
For every $k\ge1$,
\begin{equation}\label{eq:densitybound}
\sup_{r>0}\rho_k(r)\le\sqrt{2/\pi}.
\end{equation}
\end{lemma}

\begin{proof}
Equality holds for the maximum of $\rho_1$. For $k\ge2$, the lower
Stirling bound for $\Gamma(k/2)$ gives
\[
\rho_k(\sqrt{k-1})
<\frac{e^{1/2}}{\sqrt\pi}
\left(1-\frac1k\right)^{(k-1)/2}
\le\sqrt{\frac e{2\pi}}<\sqrt{\frac2\pi}.
\]
Here $(1+1/(k-1))^{k-1}\ge2$ by the binomial formula, and $e<4$.
\end{proof}

\begin{proposition}[Every active rank is bounded]\label{prop:rankbound}
Let $m>1/2$ and suppose $j_k(m)=I_\infty(m)$. If $k\ge2$, then
\begin{equation}\label{eq:radiusbound}
R_k(m)^2\le k+1
\end{equation}
and
\begin{equation}\label{eq:strongrankbound}
k\le\frac{25}{18\pi(m-1/2)^2}
<\frac1{2(m-1/2)^2}.
\end{equation}
The last, weaker bound also holds for $k=1$.
\end{proposition}

\begin{proof}
We include the second-variation argument for the necessary radius
bound; the same threshold appears in La Manna's local minimality
and instability theorem \cite{LM19}.
The centered $k$-ball of radius $R=R_k(m)$ is a symmetric Gaussian
perimeter minimizer in $\R^k$, by Proposition~\ref{prop:Gaussian}.
For an even mean-zero normal speed $f$ on its boundary, Gaussian
second variation gives
\[
\int_{\partial B_R}
\left(|\nabla f|^2-\left(1+\frac{k-1}{R^2}\right)f^2\right)
\phi_k\dd\HH^{k-1}\ge0.
\]
Take $f$ to be a nonzero degree-two spherical harmonic, of Laplace
eigenvalue $2k/R^2$. Its symmetry and zero mean make it admissible;
an even constant correction of second order enforces exact volume.
The displayed inequality becomes
$( (k+1)/R^2-1)\int f^2\phi_k\ge0$, proving
\eqref{eq:radiusbound}.

Put $\delta=m-1/2$. The median lower bound
\eqref{eq:medianbounds} and Lemma~\ref{lem:densitybound} give
\begin{align*}
\delta
&=\int_{R_k(1/2)}^{R_k(m)}\rho_k(r)\dd r\\
&\le\sqrt{\frac2\pi}
\left(\sqrt{k+1}-\sqrt{k-2/3}\right)
\le\frac56\sqrt{\frac2\pi}\,k^{-1/2}.
\end{align*}
For the last inequality,
$\sqrt{k+1}+\sqrt{k-2/3}\ge2\sqrt k$ when $k\ge2$.
Squaring reduces this fact to
\[
(k+1)(k-2/3)-(k-1/6)^2=\frac{2k}{3}-\frac{25}{36}>0.
\]
This proves \eqref{eq:strongrankbound}; the comparison with $1/2$
uses $\pi>3$. For $k=1$, the weaker bound is automatic since
$0<\delta<1/2$.
\end{proof}

Propositions~\ref{prop:profilelimit} and \ref{prop:Gaussian}, together
with Lemma~\ref{lem:orientation}, prove \eqref{eq:profile}, finite
attainment away from $1/2$, and the asserted half-mass value.
Proposition~\ref{prop:rankbound} proves \eqref{eq:rankbound}. Taking
the product of an attaining ball or its complement with $\R^{d-k}$
proves \eqref{eq:stabilization}. The nonattainment assertion at half
mass is proved in Section~\ref{sec:nonattainment}.

\section{The critical-rank asymptotics}\label{sec:critical}

\begin{lemma}[A uniform expansion near half mass]\label{lem:uniformexpansion}
Put $u=k^{-1/2}$ and $c_0=\pi^{-1/2}$. There are constants
$k_0\ge1$, $t_0>0$, and $C<\infty$, independent of $k$ and $t$,
such that, for $k\ge k_0$ and $|t|\le t_0$,
\begin{equation}\label{eq:uniformexpansion}
j_k(1/2+t)
=c_0+\frac{u^2}{18\sqrt\pi}-\frac{tu}{3}
-\sqrt\pi\,t^2+O((u+|t|)^4).
\end{equation}
Here the absolute value of the error is at most $C(u+|t|)^4$.
\end{lemma}

\begin{proof}
Differentiation of the quantile and density gives the exact identities
\begin{equation}\label{eq:derivatives}
R_k'=\frac1{j_k},\qquad
j_k'=\frac{k-1}{R_k}-R_k,\qquad
j_k''=-\frac{1+(k-1)/R_k^2}{j_k}.
\end{equation}
Lemma~\ref{lem:mediangap} consequently yields
\begin{align}
j_k(1/2)&=c_0+\frac{u^2}{18\sqrt\pi}+O(u^4),\label{eq:initJ}\\
j_k'(1/2)&=-\frac u3+O(u^3),\label{eq:initJprime}\\
j_k''(1/2)&=-2\sqrt\pi+O(u^2).\label{eq:initJsecond}
\end{align}
We justify a remainder uniform in both parameters. Let
\[
Z(t)=R_k(1/2+t)-\sqrt k,\qquad J(t)=j_k(1/2+t).
\]
Then
\begin{equation}\label{eq:ODE}
Z'=\frac1J,\qquad
J'=A(u,Z):=-2Z+u\frac{Z^2-1}{1+uZ}.
\end{equation}
The initial conditions are $Z(0)=-u/3+O(u^3)$ and
\eqref{eq:initJ}. On one fixed small interval $|t|\le t_0$, and for
all sufficiently small $u$, these ordinary differential equations
give $J\ge c_0/2$ and $Z=O(u+|t|)$, with uniform constants. For
example, these bounds follow by continuation in a compact rectangle
about $(Z,J)=(0,c_0)$, since the right-hand sides are uniformly smooth
there. Explicitly,
\[
A_Z=-1-\frac{1-u^2}{(1+uZ)^2},\qquad
A_{ZZ}=\frac{2u(1-u^2)}{(1+uZ)^3}.
\]
It follows from \eqref{eq:ODE} that
\[
J'''=\frac{A_{ZZ}-A_ZA}{J^2}=O(u+|t|).
\]
Taylor's formula with integral remainder, combined with
\eqref{eq:initJ}--\eqref{eq:initJsecond}, now has error bounded by
\[
C\bigl(u^4+|t|u^3+t^2u^2+|t|^3u+t^4\bigr),
\]
which proves \eqref{eq:uniformexpansion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:critical}]
Every attaining rank tends to infinity as $\delta\downarrow0$.
Otherwise a bounded-rank subsequence, continuity of $I_\infty=C$,
and \eqref{eq:mediangap} would contradict $I_\infty(1/2)=c_0$.

Choose an integer $k$ nearest to $(9\pi\delta^2)^{-1}$. For this
test, $u=k^{-1/2}=3\sqrt\pi\,\delta+O(\delta^3)$.
The $O(\delta^3)$ error follows from the bounded integer-rounding
error and the derivative of $x\mapsto x^{-1/2}$ at
$x\asymp\delta^{-2}$.
Lemma~\ref{lem:uniformexpansion} gives
\begin{equation}\label{eq:criticalupper}
I_\infty(1/2+\delta)
\le c_0-\frac{3\sqrt\pi}{2}\delta^2+O(\delta^4).
\end{equation}
For an attaining rank put $u=k(\delta)^{-1/2}$. One first has
$u=O(\delta)$, uniformly over all choices of attaining ranks.
If this uniform bound failed, we could choose a sequence of attaining
ranks with $u/\delta\to\infty$. Along that sequence,
$u\to0$ and \eqref{eq:uniformexpansion} gives
$j_k(1/2+\delta)=c_0+u^2/(18\sqrt\pi)+o(u^2)>c_0$, contrary to
\eqref{eq:criticalupper}.

The expansion is therefore uniform with remainder $O(\delta^4)$
at every attaining rank. Completing the square gives
\begin{align}
I_\infty(1/2+\delta)
={}&c_0-\frac{3\sqrt\pi}{2}\delta^2
+\frac{(u-3\sqrt\pi\,\delta)^2}{18\sqrt\pi}
+O(\delta^4).\label{eq:completedsquare}
\end{align}
Comparison with \eqref{eq:criticalupper} yields
$u=3\sqrt\pi\,\delta+O(\delta^2)$, hence
\eqref{eq:criticaldimension}. The nonnegative square in
\eqref{eq:completedsquare} and \eqref{eq:criticalupper} prove
\eqref{eq:criticalprofile}. Symmetry gives the expansion on the left
of half mass and differentiability at that point. No differentiability
of the lower envelope in a whole neighborhood of that point is used.
\end{proof}

\section{Half mass is not attained in finite dimension}
\label{sec:nonattainment}

\begin{proposition}\label{prop:nonattainment}
If $E\subset\R^d$ is centrally symmetric and $\ga_d(E)=1/2$, then
\begin{equation}\label{eq:stricthalf}
\per_{\ga_d}(E)>\frac1{\sqrt\pi}.
\end{equation}
\end{proposition}

\begin{proof}
Only the equality case needs to be excluded. Suppose equality holds.
Then $E$ is a symmetric perimeter minimizer in its ambient dimension;
indeed it realizes the infimum over all dimensions. A product with
$\R$ retains this property, so we may assume the ambient dimension
is at least two.

Choose the usual finite-perimeter representative of $E$.
The regularity and first-variation statements for symmetric Gaussian
minimizers, in \cite[Lemmas 4.1 and 4.3]{Hei22}, give a smooth reduced
boundary $\Sigma$ and a constant $\lambda$ such that
\begin{equation}\label{eq:lambda}
H-\langle x,\nu\rangle=\lambda
\end{equation}
there, where $\nu$ is the outward unit normal and
$H=\operatorname{div}_\Sigma\nu$.
We use only compactly supported variations on the regular part;
the classification invoked below includes the possible singular set.
Choose a regular point $x\ne0$ and a small regular patch $U$ such
that $U$ and $-U$ are disjoint. Such a point exists because the
positive perimeter is carried by the reduced boundary. Choose a
nonzero, nonnegative, even smooth function $f$ supported on
$U\cup(-U)$. Since $\nu(-x)=-\nu(x)$, the normal vector field
$f\nu$ is odd. Extend it to a compactly supported smooth ambient
field and antisymmetrize the extension to obtain
$X(-x)=-X(x)$ with $X\cdot\nu=f$ on $\Sigma$.
The flow of $X$ commutes with $x\mapsto-x$ and thus produces
centrally symmetric sets $E_s$ for both signs of small $s$.
Writing $a(s)=\ga_d(E_s)$ and $p(s)=\per_{\ga_d}(E_s)$, we have
\[
a'(0)=\int_\Sigma f\phi_d\dd\HH^{d-1}>0,
\qquad p'(0)=\lambda a'(0).
\]

By the already proved profile inequality,
$p(s)\ge I_\infty(a(s))$, with equality at $s=0$. Theorem~\ref{thm:critical}
shows that $I_\infty$ is differentiable at $1/2$ with derivative zero.
Consequently $s\mapsto p(s)-I_\infty(a(s))$ is differentiable at zero
and has a local minimum there, so $p'(0)=0$. The first-variation
identity and $a'(0)>0$ imply $\lambda=0$.

We now apply the existing self-shrinker classification
\cite[Theorem 6.1]{Hei22}. Its hypotheses are precisely minimization
in the centrally symmetric class at a fixed Gaussian volume and
$H=\langle x,\nu\rangle$ on the reduced boundary; both have just
been verified. Compactness and convexity are not extra assumptions
in that theorem. It says that the boundary is
a hyperplane through zero or a self-shrinking round cylinder. In the
latter case its active dimension $k\ge2$ has radius $\sqrt{k-1}$.
The indicator of a finite-perimeter set is constant almost everywhere
on each connected component where its distributional derivative
vanishes. The two components of the complement of this cylinder
therefore force $E$ to be its interior or exterior, up to null sets;
the two constant choices would have mass zero or one.
But \eqref{eq:medianbounds} gives
$R_k(1/2)^2>k-2/3>k-1$, so neither side has mass $1/2$.
A hyperplane through zero exchanges its two sides under $x\mapsto-x$
and cannot bound a nontrivial centrally symmetric set. Both
possibilities contradict the assumed mass. This proves
\eqref{eq:stricthalf} and completes Theorem~\ref{thm:profile}.
\end{proof}

\section{The sharp even Gaussian Cheeger inequality}

\begin{proof}[Proof of Corollary~\ref{cor:Cheeger}]
The concave symmetric profile $C=I_\infty$, extended by zero at the
endpoints, satisfies $C(1/2)=1/\sqrt\pi$. Hence
\[
C(a)\ge\frac2{\sqrt\pi}\min\{a,1-a\}.
\]
Together with Proposition~\ref{prop:Gaussian}, this proves
\eqref{eq:Cheeger}.

Let $c$ be a median of an even Lipschitz function $f$. The sets
$\{f>c+t\}$ and $\{f<c-t\}$ are centrally symmetric and have mass
at most $1/2$ for $t>0$. Layer cake and \eqref{eq:Cheeger}, followed
by Gaussian coarea, give
\begin{align*}
\int|f-c|\dd\ga_d
&=\int_0^\infty
 \bigl[\ga_d(f>c+t)+\ga_d(f<c-t)\bigr]\dd t\\
&\le\frac{\sqrt\pi}{2}\int_0^\infty
 \bigl[\per_{\ga_d}(\{f>c+t\})
       +\per_{\ga_d}(\{f<c-t\})\bigr]\dd t\\
&=\frac{\sqrt\pi}{2}\int|\nabla f|\dd\ga_d.
\end{align*}
A median minimizes the integral over constants, proving
\eqref{eq:L1}. Finally, centered half-mass balls have perimeter
tending to $1/\sqrt\pi$ by Lemma~\ref{lem:mediangap}. Their
indicators, approximated by even radial Lipschitz functions, prove
sharpness in both formulations. More explicitly, for a fixed
half-mass ball $B$, radial transition layers give functions
$0\le f_\varepsilon\le1$ with
\[
f_\varepsilon\longrightarrow\mathbf1_B
\quad\hbox{in }L^1(\ga_k),\qquad
\int|\nabla f_\varepsilon|\dd\ga_k
\longrightarrow\per_{\ga_k}(B).
\]
The map $f\mapsto\inf_c\|f-c\|_{L^1(\ga_k)}$ is
$1$-Lipschitz in $L^1$, and its value at $\mathbf1_B$ is $1/2$.
First letting $\varepsilon\downarrow0$ and then $k\to\infty$
shows that the functional constant cannot be decreased.
\end{proof}

\begin{remark}[Strictness and the centering constant]
The set inequality is strict in each finite dimension whenever the
mass is nontrivial. At half mass this is
Proposition~\ref{prop:nonattainment}. If $0<a<1/2$, choose an
attaining rank $k$ for $C(a)=j_k(1-a)$. The concavity of
$q\mapsto j_k(1-q)$, its zero value at $q=0$, and
Lemma~\ref{lem:mediangap} give
\[
C(a)\ge2a\,j_k(1/2)>\frac{2a}{\sqrt\pi}.
\]
Complementation handles $a>1/2$. The functional statement is
centered at a median, equivalently at the best constant in $L^1$;
no replacement of this constant by the mean is asserted.
\end{remark}

\section*{Declaration of generative AI use}
OpenAI's ChatGPT and Codex were used in developing and examining
mathematical arguments, checking calculations, locating literature,
and drafting and revising the exposition and \LaTeX{} source.
AI-generated output is not treated as an independent source of
mathematical verification. Responsibility for the final content,
including all proofs and references, rests with the author.


\begin{thebibliography}{99}

\bibitem{BCJ26}
M. Barchiesi, F. Cagnetti, and V. Julin,
\emph{Double-arc rearrangement and the symmetric isoperimetric problem
in Gauss space}, preprint (2026), arXiv:2610.15133v1.
\url{https://arxiv.org/abs/2610.15133v1}.

\bibitem{BJ20}
M. Barchiesi and V. Julin,
\emph{Symmetry of minimizers of a Gaussian isoperimetric problem},
Probab. Theory Related Fields \textbf{177} (2020), 217--256.
\href{https://doi.org/10.1007/s00440-019-00947-9}
{doi:10.1007/s00440-019-00947-9}.

\bibitem{Bar01}
F. Barthe,
\emph{An isoperimetric result for the Gaussian measure and unconditional sets},
Bull. London Math. Soc. \textbf{33} (2001), no. 4, 408--416.
\href{https://doi.org/10.1017/S0024609301008141}
{doi:10.1017/S0024609301008141}.

\bibitem{BP06}
C. Berg and H. L. Pedersen,
\emph{The Chen--Rubin conjecture in a continuous setting},
Methods Appl. Anal. \textbf{13} (2006), no. 1, 63--88.
\href{https://doi.org/10.4310/MAA.2006.v13.n1.a4}
{doi:10.4310/MAA.2006.v13.n1.a4}.

\bibitem{CR86}
J. Chen and H. Rubin,
\emph{Bounds for the difference between median and mean of gamma
and Poisson distributions},
Statist. Probab. Lett. \textbf{4} (1986), no. 6, 281--283.
\href{https://doi.org/10.1016/0167-7152(86)90044-1}
{doi:10.1016/0167-7152(86)90044-1}.

\bibitem{Hei21}
S. Heilman,
\emph{Symmetric convex sets with minimal Gaussian surface area},
Amer. J. Math. \textbf{143} (2021), no. 1, 53--94.
\href{https://doi.org/10.1353/ajm.2021.0000}
{doi:10.1353/ajm.2021.0000}.

\bibitem{Hei22}
S. Heilman,
\emph{Convex cylinders and the symmetric Gaussian isoperimetric
problem}, preprint (2022), arXiv:2204.12003.
\url{https://arxiv.org/abs/2204.12003}.

\bibitem{LM19}
D. A. La Manna,
\emph{Local minimality of the ball for the Gaussian perimeter},
Adv. Calc. Var. \textbf{12} (2019), no. 2, 193--210.
\href{https://doi.org/10.1515/acv-2017-0007}
{doi:10.1515/acv-2017-0007}.

\bibitem{Mag12}
F. Maggi,
\emph{Sets of Finite Perimeter and Geometric Variational Problems:
An Introduction to Geometric Measure Theory},
Cambridge Studies in Advanced Mathematics, vol. 135,
Cambridge University Press, 2012.

\bibitem{Mil26}
E. Milman,
\emph{The symmetric Gaussian isoperimetric problem in the plane},
preprint (2026), arXiv:2611.12456v1.
\url{https://arxiv.org/abs/2611.12456v1}.

\bibitem{Via23}
C. Viana,
\emph{Isoperimetry and volume preserving stability in real projective
spaces},
J. Differential Geom. \textbf{125} (2023), no. 1, 187--205.
\href{https://doi.org/10.4310/jdg/1695236595}
{doi:10.4310/jdg/1695236595}.

\end{thebibliography}
\end{document}